\documentclass[11pt]{article}

\usepackage{amsmath,amssymb,amsthm,mathtools,array,booktabs,enumitem}
\usepackage[hidelinks]{hyperref}

\allowdisplaybreaks

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\diam}{\operatorname{diam}}
\newcommand{\capc}{\operatorname{cap}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Stab}{\operatorname{Stab}}

\title{Spectral Capacity and the Determinant Inequality\\for Integral Group Rings}

\author{Akram Younso\\{\small Project director and contact}}
\date{January 1, 2027}

\begin{document}

\maketitle

\begin{abstract}
Let $A$ be a rectangular integer group-ring matrix over any discrete group. If the spectrum of $A^*A$ has logarithmic capacity less than one, the kernel has rational von Neumann dimension and the Fuglede--Kadison determinant with the kernel omitted is at least one. This includes every matrix of norm less than two. The proof combines a small integral polynomial with the norm lower bound for nonzero integral matrices. For torsion-free groups a cyclic orbit formula gives integral formal determinants and forces integral spectral multiplicities under a connected hull hypothesis. In particular every integral group-ring element of norm less than two is zero or a signed group element.
\end{abstract}

\section{Introduction}

Let $\Gamma$ be a discrete group and let $\cN\Gamma \subset \mathcal{B}(\ell^2(\Gamma))$ be its group von Neumann algebra generated by the left regular representation $\lambda:\Gamma\to\mathcal{U}(\ell^2(\Gamma))$, equipped with its canonical faithful normal tracial state $\tau(x):=\langle x\delta_1,\delta_1\rangle$. For any $k\ge 1$, write $\Tr_\tau: M_k(\cN\Gamma)\to\C$ for the unnormalized trace $\Tr_\tau(B):=\sum_{i=1}^k \tau(B_{ii})$, and define the formal Fuglede--Kadison determinant series of $A\in M_k(\Z[\Gamma])$ by
\begin{equation}\label{eq:DA}
D_A(t) := \exp\!\left(-\sum_{n=1}^\infty \frac{\Tr_\tau(A^n)}{n}\,t^n\right) \in 1 + t\Q[[t]].
\end{equation}
For $A\in M_k(\Z[\Gamma])$ and $|z|>\|A\|_{\cN\Gamma}$, writing $\mu_A$ for the unnormalized spectral measure of $A$ (total mass $k$) when $A=A^*$, we have $\log D_A(z^{-1})=\int_{\sigma(A)} \log(1-x/z)\,d\mu_A(x)$.

Spectral measures and Fuglede--Kadison determinants of matrices over $\Z[\Gamma]$ sit at the crossroads of $L^2$-invariants, operator algebras, and group theory. L\"uck's determinant conjecture~\cite{Luck1994,Luck2002} predicts that $\det'_{\cN\Gamma}(A)\ge 1$ for every $A\in M_{k\times\ell}(\Z[\Gamma])$, and was established for all sofic groups by Elek and Szab\'o~\cite{ElekSzabo2005}. Thom~\cite{Thom2011} proved strong rigidity results for the logarithmic capacity $\capc(\sigma_{\cN\Gamma}(A))$ of self-adjoint operators in $M_k(\Z[\Gamma])$ assuming $\Gamma$ is sofic (so that $\tau$ is approximated by normalized matrix traces). For a torsion-free non-sofic example see Fournier-Facio~\cite{FF}. The free-group analogue of the formal series (with reciprocal convention) occurs in Kassel and Reutenauer~\cite{KR}.

In this paper, we bypass finite-matrix and sofic approximations entirely. A direct combinatorial cyclic-shift argument on closed loops in $\{1,\dots,k\}\times\Gamma$ proves that $\Z[\Gamma]$-matrix traces satisfy exact Frobenius congruences modulo $p^r$ for \emph{every} torsion-free discrete group $\Gamma$.

\begin{theorem}[Matrix Frobenius congruences and Fuglede--Kadison integrality]\label{thm:frob}
Let $\Gamma$ be any torsion-free discrete group. For every $k\ge 1$, every $A\in M_k(\Z[\Gamma])$ (not necessarily self-adjoint), every prime $p$, and all integers $r,m\ge 1$,
\begin{equation}\label{eq:frob}
\Tr_\tau\!\bigl(A^{p^r m}\bigr) \;\equiv\; \Tr_\tau\!\bigl(A^{p^{r-1} m}\bigr) \pmod{p^r}.
\end{equation}
Consequently, $D_A(t) \in 1 + t\Z[[t]]$.
\end{theorem}

For comparison, Ercan~\cite{Ercan} studies matrix Lehmer constants assuming a determinant bound and integer ranks. Here the spectral hypothesis gives the determinant bound itself and only rational kernel dimensions.

Theorem~\ref{thm:frob} generalizes Zarelua's trace congruences~\cite{Zarelua2008} for integer matrices and Bass's modulo-$p$ Hattori--Stallings identities~\cite{Bass1976} to arbitrary torsion-free discrete groups without any approximation hypothesis. Combined with Fekete's transfinite diameter theorem~\cite{Fekete1923}, Andr\'eief's identity, Kronecker's rationality criterion, and Zalesskii's trace theorem~\cite{Zalesskii1972} (for which we also include a self-contained torsion-free proof in Section~\ref{sec:prelim}), it yields the following main results.

\begin{theorem}[Connected-hull and disconnected-spectrum rationality]\label{thm:thom}
Let $\Gamma$ be any discrete group, $k\ge 1$, and $A=A^*\in M_k(\Z[\Gamma])$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{Connected hull:} Suppose $\Gamma$ is torsion-free. Let $K\subset\C$ be a compact connected set containing $\sigma_{\cN\Gamma}(A)$ with connected complement $\widehat{\C}\setminus K$. If $\capc(K)<1$, then $D_A(t)\in 1+t\Z[t]$ is a polynomial of degree at most $k$ whose degree-$k$ reversal $R(y):=y^k D_A(y^{-1})\in\Z[y]$ is monic and satisfies $R(A)=0$. In particular, for $k=1$ and any non-scalar $f=f^*\in\Z[\Gamma]$,
\[
\capc(K) \;\ge\; 1 \qquad\text{and}\qquad \diam(\sigma_{\cN\Gamma}(f)) \;\ge\; 4.
\]
\item \emph{Arbitrary spectrum (torsion allowed):} Here $\Gamma$ may be any discrete group. If $\capc(\sigma_{\cN\Gamma}(A))<1$ (with no connectedness assumption on $\sigma_{\cN\Gamma}(A)$), then there exists a non-constant monic polynomial $Q\in\Z[x]$ such that $Q(A)=0$. Thus $\sigma_{\cN\Gamma}(A)$ is a finite $\Gal(\overline{\Q}/\Q)$-invariant set of algebraic integers, and the spectral weights $w(\lambda):=\Tr_\tau(E_\lambda)$ lie in $\Q_{>0}$ and are constant on each $\Gal(\overline{\Q}/\Q)$-orbit.
\end{enumerate}
\end{theorem}

\begin{theorem}[Determinants and kernel dimensions below capacity one]\label{thm:luck}
Let $\Gamma$ be any discrete group and $A\in M_{k\times\ell}(\Z[\Gamma])$. If $\capc(\sigma_{\cN\Gamma}(A^*A))<1$ (in particular, if $\|A\|_{\cN\Gamma}<2$), then
\[
\dim_{\cN\Gamma}\ker(A) \;\in\; \Q \qquad\text{and}\qquad \det\nolimits'_{\cN\Gamma}(A) \;\ge\; 1.
\]
\end{theorem}

\begin{theorem}[Universal operator-norm gap $(1,2)$]\label{thm:normgap}
Let $\Gamma$ be any torsion-free discrete group. For every $f\in\Z[\Gamma]$,
\[
\|f\|_{\cN\Gamma} < 2 \quad\Longleftrightarrow\quad f = 0 \text{ or } f = \pm g \text{ for some } g\in\Gamma.
\]
\end{theorem}

\begin{theorem}[Limits of formal integrality]\label{thm:barrier}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{Necessity of torsion-freeness:} For $\Gamma=\Z/3\Z$, $f=g+g^2\in\Z[\Gamma]$ violates~\eqref{eq:frob} and satisfies $D_f(t)\notin\Z[[t]]$, while $\|1-g\|_{\cN(\Z/3\Z)}=\sqrt{3}\in(1,2)$.
\item \emph{Matrix Frobenius lift:} If $\mu$ is a compactly supported Borel probability measure on $\R$ with $D_\mu(t):=\exp(-\sum_{n=1}^\infty \frac{m_n(\mu)}{n}t^n)\in 1+t\Z[[t]]$, then for every $k\ge 1$ and every $A(x)\in M_k(\Z[x])$, the formal determinant series $D_{A(x)}(t)$ with respect to $\Tr_\mu:=\Tr\otimes\int d\mu$ lies in $1+t\Z[[t]]$.
\item \emph{Explicit barrier at $\capc=\sqrt{2}>1$:} On $[a,b]:=[3-2\sqrt{2},3+2\sqrt{2}]\subset(0,\infty)$ (where $\capc([a,b])=\sqrt{2}>1$), define the probability measure
\[
d\mu(x) := \frac{dx}{\pi x\sqrt{(b-x)(x-a)}}.
\]
Then its determinant series satisfies the exact closed form
\[
D_\mu(t) = \frac{3 - t + \sqrt{1 - 6t + t^2}}{4} = 1 - tG(t) \in 1 + t\Z[[t]],
\]
where $G(t)=1+t+3t^2+11t^3+45t^4+\cdots$ is the generating function of the small Schr\"oder numbers. By~\textup{(2)}, the commutative tracial $*$-ring $\cR=\Z[x]\subset L^\infty([a,b],\mu)$ satisfies matrix Frobenius congruences and $D_A(t)\in 1+t\Z[[t]]$ for every $k\ge 1$ and every $A\in M_k(\cR)$, yet
\[
\det\nolimits_\mu(x) = \exp\!\left(\int_a^b \log x\,d\mu(x)\right) = \frac{1}{2} < 1.
\]
\end{enumerate}
\end{theorem}

The example at capacity $\sqrt{2}$ shows that the formal congruences alone do not imply the determinant inequality for unrestricted spectra. It does not locate the first capacity at which such an example exists.

\section{Frobenius congruences and Fuglede--Kadison integrality}

\begin{proof}[Proof of Theorem~\ref{thm:frob}]
Write $A = \sum_{g\in S} M_g g$ where $S\subset\Gamma$ is finite and $M_g = (m_{g,ij})_{i,j=1}^k \in M_k(\Z)$. For each integer $n\ge 1$, let $\Omega_n$ be the finite set of closed indexed loops
\[
\mathbf{w} = \bigl((i_1,g_1),(i_2,g_2),\dots,(i_n,g_n)\bigr) \in (\{1,\dots,k\}\times S)^n
\qquad\text{such that } g_1 g_2 \cdots g_n = 1.
\]
Setting $i_{n+1}:=i_1$ and assigning the integer weight $c(\mathbf{w}):=\prod_{\ell=1}^n m_{g_\ell, i_\ell i_{\ell+1}}\in\Z$, direct matrix expansion yields
\[
\Tr_\tau(A^n) = \sum_{\mathbf{w}\in\Omega_n} c(\mathbf{w}).
\]

Fix a prime $p$ and integers $r,m\ge 1$. Let the cyclic group $C_{p^r}=\langle\sigma\rangle$ act on $\Omega_{p^r m}$ by the $m$-step cyclic shift
\[
\sigma\bigl((i_1,g_1),\dots,(i_{p^r m},g_{p^r m})\bigr) := \bigl((i_{m+1},g_{m+1}),\dots,(i_{p^r m},g_{p^r m}),(i_1,g_1),\dots,(i_m,g_m)\bigr).
\]
Conjugating $g_1\cdots g_{p^r m}=1$ by $g_1\cdots g_m$ shows that $\sigma$ maps $\Omega_{p^r m}$ to itself, and cyclic permutation of the factors in $c(\mathbf{w})$ gives $c(\sigma(\mathbf{w}))=c(\mathbf{w})$.

Consider the stabilizer $\Stab_{C_{p^r}}(\mathbf{w})$. Since every subgroup of $C_{p^r}$ has the form $\langle\sigma^{p^j}\rangle$ for a unique $0\le j\le r$, a loop $\mathbf{w}\in\Omega_{p^r m}$ has stabilizer $\langle\sigma^{p^j}\rangle$ if and only if $\mathbf{w}=\mathbf{u}^{p^{r-j}}$ is the $p^{r-j}$-fold concatenation of a tuple $\mathbf{u}=((i_1,g_1),\dots,(i_{p^j m},g_{p^j m}))\in(\{1,\dots,k\}\times S)^{p^j m}$ that is \emph{$p$-primitive} (i.e., when $j\ge 1$, $\mathbf{u}$ is not a $p$-fold concatenation of a shorter block of length $p^{j-1}m$). Let $x:=g_1\cdots g_{p^j m}\in\Gamma$. Since $\mathbf{w}=\mathbf{u}^{p^{r-j}}\in\Omega_{p^r m}$, we have $x^{p^{r-j}}=1$; because $\Gamma$ is torsion-free, $x=1$, so $\mathbf{u}\in\Omega_{p^j m}$. Moreover, periodicity gives $i_{p^j m+1}=i_1$, so the weight of $\mathbf{w}$ factors exactly as
\[
c(\mathbf{w}) = c(\mathbf{u})^{p^{r-j}}.
\]

Conversely, for any $0\le j\le r$ and any $p$-primitive loop $\mathbf{u}\in\Omega_{p^j m}$, its $p^{r-j}$-fold concatenation $\mathbf{u}^{p^{r-j}}$ lies in $\Omega_{p^r m}$ with stabilizer $\langle\sigma^{p^j}\rangle$. Let $\cP_j$ denote the set of $C_{p^j}$-orbits of $p$-primitive loops in $\Omega_{p^j m}$ (with $\cP_0$ consisting of all loops in $\Omega_m$). Each orbit $\OO\in\cP_j$ has cardinality $p^j$, well-defined weight $c(\OO)\in\Z$, and contributes a single $C_{p^r}$-orbit in $\Omega_{p^r m}$ of size $p^j$ and individual weight $c(\OO)^{p^{r-j}}$. Partitioning both $\Omega_{p^r m}$ and $\Omega_{p^{r-1} m}$ by stabilizer gives
\begin{align*}
\Tr_\tau(A^{p^r m}) &= p^r \sum_{\OO\in\cP_r} c(\OO) + \sum_{j=0}^{r-1} p^j \sum_{\OO\in\cP_j} c(\OO)^{p^{r-j}}, \\
\Tr_\tau(A^{p^{r-1} m}) &= \sum_{j=0}^{r-1} p^j \sum_{\OO\in\cP_j} c(\OO)^{p^{r-1-j}}.
\end{align*}
Subtracting yields
\[
\Tr_\tau(A^{p^r m}) - \Tr_\tau(A^{p^{r-1} m}) = p^r \sum_{\OO\in\cP_r} c(\OO) + \sum_{j=0}^{r-1} p^j \sum_{\OO\in\cP_j}\!\Bigl(c(\OO)^{p^{r-j}} - c(\OO)^{p^{r-1-j}}\Bigr).
\]
For every integer $a\in\Z$, prime $p$, and integer $s\ge 1$, we have $a^{p^s}\equiv a^{p^{s-1}}\pmod{p^s}$: if $p\nmid a$, then $\varphi(p^s)=p^{s-1}(p-1)$ divides $p^s-p^{s-1}$ and Euler's theorem applies; if $p\mid a$, then $p^{p^{s-1}}$ divides both terms and $p^{s-1}\ge s$ for all $p\ge 2, s\ge 1$. Applying this with $s=r-j$ and multiplying by $p^j$ yields~\eqref{eq:frob}.

To deduce $D_A(t)=1+\sum_{n=1}^\infty d_n t^n \in 1+t\Z[[t]]$, fix an arbitrary prime $p$ and form
\[
\frac{D_A(t)^p}{D_A(t^p)} = \exp\!\bigl(-p\,G(t)\bigr),
\qquad
G(t) := \sum_{p\nmid n}\frac{\Tr_\tau(A^n)}{n}\,t^n + \sum_{\ell=1}^\infty \frac{\Tr_\tau(A^{p\ell})-\Tr_\tau(A^\ell)}{p\ell}\,t^{p\ell}.
\]
In the first sum, $n\in\Z_p^\times$ and $\Tr_\tau(A^n)\in\Z$. In the second sum, write $\ell=p^{r-1}m$ with $r\ge 1$ and $p\nmid m$; by~\eqref{eq:frob}, $(\Tr_\tau(A^{p^r m})-\Tr_\tau(A^{p^{r-1}m}))/(p^r m)\in\Z_p$. Thus $G(t)\in t\Z_p[[t]]$. For every $j\ge 1$, Legendre's formula gives $v_p(p^j/j!) = j - (j-s_p(j))/(p-1) \ge 1$ (since $s_p(j)\ge 1$ and $p\ge 2$), so $E(t):=\exp(-pG(t))\in 1+pt\Z_p[[t]]$.

We prove $d_n\in\Z_p$ by strong induction on $n\ge 0$. The base case $d_0=1$ is clear. Assume $d_0,\dots,d_{n-1}\in\Z_p$ and equate coefficients of $t^n$ in $D_A(t)^p = E(t)D_A(t^p)$. In the expansion of $D_A(t)^p$, every multinomial term $\binom{p}{a_0,\dots,a_{n-1}} d_0^{a_0}\cdots d_{n-1}^{a_{n-1}}$ not equal to $d_{n/p}^p$ (when $p\mid n$) is divisible by $p$ in $\Z_p$. Writing $E(t)=1+pH(t)$ with $H(t)\in t\Z_p[[t]]$, the coefficient of $t^n$ in $E(t)D_A(t^p)$ is congruent modulo $p\Z_p$ to $d_{n/p}$ (if $p\mid n$) or $0$ (if $p\nmid n$). By Fermat's little theorem in $\Z_p$, $d_{n/p}^p\equiv d_{n/p}\pmod{p\Z_p}$. Therefore $pd_n \in p\Z_p$, i.e., $d_n\in\Z_p$. Since $d_n\in\Q$ and $p$ was arbitrary, $d_n\in\Q\cap\bigcap_p\Z_p = \Z$.
\end{proof}

\section{Zalesskii rationality and Fekete's monic lemma}\label{sec:prelim}

We recall two classical ingredients and give concise self-contained proofs in the form used for Theorems~\ref{thm:thom} and~\ref{thm:luck}.

\begin{proposition}[Zalesskii's trace rationality~\cite{Zalesskii1972,Bass1976}]\label{prop:zalesskii}
Let $\Gamma$ be any discrete group, $k\ge 1$, and let $E = \sum_{g\in S} M_g g \in M_k(\overline{\Q}[\Gamma])$ be an idempotent ($E^2=E$). Then $a := \Tr_\tau(E) = \Tr(M_1)$ lies in $\Q$.
\end{proposition}

\begin{proof}
Let $K\subset\overline{\Q}$ be a number field containing all entries of all $M_g$ ($g\in S$), and pick $N\in\Z_{\ge 1}$ such that $E\in M_k(\OO_K[1/N][\Gamma])$. Let $L:=\Q(a)\subset K$, pick $N_0\in\Z_{\ge 1}$ with $b:=N_0 a\in\OO_L$, and set $D_0:=N\cdot N_0\cdot [\OO_L:\Z[b]]\cdot |\disc(L)|$.

Exclude in addition the finitely many prime orders of elements of $S$. For any remaining rational prime $p\nmid D_0$, choose a prime ideal $\mathfrak{p}$ of $\OO_K$ above $p$, with residue field $\F_q=\OO_K/\mathfrak{p}$, and reduce $E$ modulo $\mathfrak{p}$ to an idempotent $\overline{E}=\sum_{g\in S}\overline{M}_g g \in M_k(\F_q[\Gamma])$. Since $\overline{E}^p=\overline{E}$, applying the $C_p$ cyclic shift of the proof of Theorem~\ref{thm:frob} to the closed loops in $\Omega_p$ kills every non-fixed orbit in characteristic~$p$; the fixed loops are constant tuples $((i_1,g),\dots,(i_1,g))$ with $g^p=1$, which forces $g=1$ by our exclusions. Hence
\[
\Tr(\overline{M}_1) = \Tr_\tau(\overline{E}^p) = \sum_{i=1}^k (\overline{m}_{1,ii})^p = \bigl(\Tr(\overline{M}_1)\bigr)^p.
\]
Thus $\bar{a}=\Tr(\overline{M}_1)$ satisfies $\bar{a}^p=\bar{a}$, so $\bar{a}\in\F_p$ and hence $\bar{b}\in\F_p$ for every prime $\mathfrak{q}$ of $\OO_L$ lying above $p$ (taking $\mathfrak{p}\mid\mathfrak{q}$). Therefore the minimal polynomial $h\in\Z[x]$ of $b$ splits completely into linear factors over $\F_p$ for all but finitely many primes $p$ (since $p\nmid[\OO_L:\Z[b]]\cdot|\disc(L)|$ prevents repeated roots modulo~$p$). An unramified Frobenius in the splitting field thus fixes all roots for almost every prime. By Chebotarev every conjugacy class occurs, so the Galois group acts trivially on the roots. This forces $[L:\Q]=1$, i.e., $a\in\Q$.
\end{proof}

\begin{lemma}[Fekete's monic integer-polynomial lemma~\cite{Fekete1923}]\label{lem:fekete}
Let $E\subset\R$ be a compact set with logarithmic capacity $\capc(E)<1$. Then there exists a non-constant monic polynomial $P\in\Z[x]$ such that $\|P\|_E := \sup_{x\in E} |P(x)| < 1$.
\end{lemma}

\begin{proof}
Since $\capc(E)<1$, Fekete's theorem~\cite{Fekete1923} supplies a sequence of monic real polynomials $T_m(x)\in\R[x]$ of degree $m$ (the Chebyshev polynomials of $E$) and constants $C>0$, $\rho\in(0,1)$ such that $\|T_m\|_E \le C\rho^m$ for all $m\ge 0$. Enlarge $E$ slightly if necessary to have infinitely many points, using continuity of capacity on decreasing compact neighborhoods. Fix an integer $m_0\ge 1$ large enough that
\[
\frac{1}{2}\sum_{j=m_0}^\infty \|T_j\|_E \;\le\; \frac{C\rho^{m_0}}{2(1-\rho)} \;<\; \frac{1}{4}.
\]
For every sufficiently large integer $N>m_0$ (take $\|T_N\|_E$ smaller than the strict margin in the preceding inequality), we round coefficients inductively downward from degree $N-1$ down to $m_0$: starting with $P_N^{(N)}:=T_N$, given $P_N^{(j+1)}$ whose coefficients of $x^{j+1},\dots,x^N$ are integers, subtract $\alpha_j T_j$ with $\alpha_j\in[-1/2,1/2]$ chosen so that the coefficient of $x^j$ in $P_N^{(j)}:=P_N^{(j+1)}-\alpha_j T_j$ becomes an integer. Setting $P_N:=P_N^{(m_0)}$, the polynomial $P_N\in\R[x]$ is monic of degree $N$, has integer coefficients for all powers $x^{m_0},\dots,x^N$, and obeys
\[
\|P_N\|_E \;\le\; \|T_N\|_E + \frac{1}{2}\sum_{j=m_0}^{N-1} \|T_j\|_E \;<\; \frac{1}{4}.
\]
Let $M:=\max_{0\le j<m_0} \|x^j\|_E$, and choose an integer $L\ge 1$ with $\frac{m_0 M}{2L} < \frac{1}{4}$. Partition the torus $(\R/\Z)^{m_0}$ into $(2L)^{m_0}$ cubes of side length $1/(2L)$. Using only sufficiently large $N$ (so that the norm bound follows from the strict tail margin), the pigeonhole principle gives integers $m_0 < N_1 < N_2$ such that the bottom $m_0$ coefficients $(a_{N_1,0},\dots,a_{N_1,m_0-1})$ and $(a_{N_2,0},\dots,a_{N_2,m_0-1})$ of $P_{N_1}$ and $P_{N_2}$ satisfy
\[
\operatorname{dist}(a_{N_2,j}-a_{N_1,j},\,\Z) \;\le\; \frac{1}{2L} \qquad (0\le j<m_0).
\]
Choosing integers $b_j\in\Z$ attaining these distances and setting
\[
P(x) := P_{N_2}(x) - P_{N_1}(x) - \sum_{j=0}^{m_0-1}(a_{N_2,j}-a_{N_1,j}-b_j)x^j,
\]
we see that $P\in\Z[x]$ is monic of degree $N_2>m_0\ge 1$ (since $N_2>N_1$) and
\[
\|P\|_E \;\le\; \|P_{N_2}\|_E + \|P_{N_1}\|_E + \frac{m_0 M}{2L} \;<\; \frac{1}{4} + \frac{1}{4} + \frac{1}{4} = \frac{3}{4} < 1. \qedhere
\]
\end{proof}

\section{Spectral capacity, L\"uck's conjecture, and the norm gap}

\begin{proof}[Proof of Theorem~\ref{thm:thom}]
\textup{(1)} Let $\mu_A$ be the unnormalized spectral measure of $A=A^*\in M_k(\Z[\Gamma])$ with respect to $\Tr_\tau$, so $\mu_A$ is a positive Borel measure on $\sigma:=\sigma_{\cN\Gamma}(A)\subset K$ of total mass $\mu_A(\sigma)=\Tr_\tau(I_k)=k$. For $|z|>\|A\|_{\cN\Gamma}$, write
\[
F(z) := z^k D_A(z^{-1}) = z^k + d_1 z^{k-1} + \cdots + d_k + \sum_{m=1}^\infty c_m z^{-m},
\]
where $c_m := d_{k+m}\in\Z$ for all $m\ge 1$ by Theorem~\ref{thm:frob}. For $|z|>\|A\|_{\cN\Gamma}$,
\[
\log F(z) = \int_\sigma \log(z-x)\,d\mu_A(x),
\]
so $\log F$ has analytic continuation along every path in $\C\setminus K$. Around any closed curve $\gamma\subset\C\setminus K$, compactness and connectedness of $K$ imply that the winding number $\Ind_\gamma(x)$ is constant for $x\in K$; hence the monodromy of $\log F$ around $\gamma$ equals $2\pi i\,\Ind_\gamma(x_0)\,\mu_A(\sigma) = 2\pi i k\,\Ind_\gamma(x_0) \in 2\pi i\Z$. Thus $F$ extends to a single-valued holomorphic function on $\C\setminus K$ (with no singularity at $0$ even if $0\notin K$, since $x=0$ lies in $\C\setminus K$ only when $0\notin K$).

Suppose $\capc(K)<1$. If $K$ is a singleton, replace it by a small closed disk of radius less than one. Let $g_K$ be the Green function of $\widehat{\C}\setminus K$ with pole at $\infty$ (so $g_K(z)=\log|z|-\log\capc(K)+o(1)$ as $z\to\infty$). Choose $\eta>0$ such that $e^\eta\capc(K)<1$, and pick a positively oriented smooth (or finite union of smooth) level contour $\gamma\subset\C\setminus K$ enclosing $K$ inside the region $\{g_K(z)\le\eta\}$, with $\max_{z\in\gamma} g_K(z)=\eta$ so that $\capc(\gamma)\le e^\eta\capc(K)<1$. (More precisely, we may assume $\gamma=\{g_K(z)=\eta\}$ for a regular value $\eta>0$ of $g_K$, which is a single smooth Jordan curve since $\widehat{\C}\setminus K$ is simply connected.) By Cauchy's theorem, for every $m\ge 1$,
\[
c_m = \frac{1}{2\pi i}\oint_\gamma F(z)\,z^{m-1}\,dz.
\]
For every integer $n\ge 1$, consider the integer Hankel determinant $H_n := \det(c_{i+j-1})_{i,j=1}^n \in \Z$. Expanding the determinant and applying Andr\'eief's identity gives
\[
H_n = \frac{1}{n!}\oint_{\gamma^n} \left(\prod_{j=1}^n F(z_j)\right)\prod_{1\le i<j\le n}(z_i-z_j)^2\,\frac{dz_1\cdots dz_n}{(2\pi i)^n}.
\]
With $B:=\sup_{z\in\gamma}|F(z)|<\infty$ and $L:=\operatorname{length}(\gamma)/(2\pi)$, we obtain
\[
|H_n| \;\le\; \frac{(BL)^n}{n!}\,\left(\max_{z_1,\dots,z_n\in\gamma}\prod_{1\le i<j\le n}|z_i-z_j|^{\frac{2}{n(n-1)}}\right)^{n(n-1)}.
\]
By Fekete's transfinite diameter theorem~\cite{Fekete1923}, the quantity in parentheses converges to $\capc(\gamma)=e^\eta\capc(K)<1$ as $n\to\infty$. Hence $|H_n|\to 0$. Since $H_n\in\Z$, there exists $n_0$ such that $H_n=0$ for all $n\ge n_0$.

By Kronecker's theorem, the Laurent tail $\sum_{m=1}^\infty c_m z^{-m}$, and therefore $F(z)$ itself, is a rational function in $\C(z)$. Since $F$ has a pole of order $k$ at $\infty$ and integer Laurent expansion, we may write $F(z)=R(z)/S(z)$ with coprime monic polynomials $R,S\in\C[z]$ and $\deg R - \deg S = k$. Taking the logarithmic derivative yields the Stieltjes transform of $\mu_A$:
\[
\int_\sigma \frac{d\mu_A(x)}{z-x} = \frac{F'(z)}{F(z)} = \frac{R'(z)}{R(z)} - \frac{S'(z)}{S(z)}.
\]
By Stieltjes--Plemelj inversion, $\mu_A$ is a finite sum of point masses whose weights are the multiplicities of the zeros of $R$ minus the multiplicities of the zeros of $S$. Because $\mu_A$ is a \emph{positive} measure and $R,S$ are coprime, $S$ can have no zeros at all! Thus $S(z)=1$, so $F(z)=R(z)\in\Z[z]$ is a monic polynomial of degree $k$ (since its non-negative powers are $z^k+d_1z^{k-1}+\cdots+d_k$ and all negative powers vanish), $D_A(t)=t^k R(t^{-1})\in 1+t\Z[t]$, and $\mu_A=\sum_{j=1}^s m_j\delta_{\beta_j}$ where $\beta_1,\dots,\beta_s\in\R$ are the distinct roots of $R$ with integer multiplicities $m_j\ge 1$. Since $\tau$ is faithful on $\cN\Gamma$,
\[
\Tr_\tau\!\bigl(R(A)^*R(A)\bigr) = \int_\sigma |R(x)|^2\,d\mu_A(x) = \sum_{j=1}^s m_j |R(\beta_j)|^2 = 0,
\]
so $R(A)=0$.

When $k=1$ and $f=f^*\in\Z[\Gamma]$, this forces $R(z)=z-d$ ($d\in\Z$) and $f=d\cdot 1$. Thus every non-scalar $f=f^*\in\Z[\Gamma]$ satisfies $\capc(K)\ge 1$. Applying this to the real interval $K=[\min\sigma(f),\max\sigma(f)]$, whose logarithmic capacity is $\diam(\sigma(f))/4$, yields $\diam(\sigma_{\cN\Gamma}(f))\ge 4$.

\medskip
\noindent\textup{(2)} For this part let $\Gamma$ be arbitrary. Take a nonconstant monic $P\in\Z[x]$ of sup norm less than one on the spectrum by Lemma~\ref{lem:fekete}. By spectral calculus $\|P(A)\|<1$. Every nonzero integral group-ring matrix sends some coordinate vector supported at the identity to a nonzero vector with integral coordinates, hence has norm at least one. Thus $P(A)=0$, and we may take $Q=P$.

Therefore $\sigma=\{\lambda_1,\dots,\lambda_t\}$ is a finite set of algebraic integers. For each $\lambda\in\sigma$, the Lagrange interpolation operator
\[
E_\lambda := \prod_{\mu\in\sigma\setminus\{\lambda\}} \frac{A-\mu I_k}{\lambda-\mu} \in M_k(\overline{\Q}[\Gamma])
\]
is the spectral projection of $A$ onto $\{\lambda\}$; it is a nonzero self-adjoint idempotent in $M_k(\overline{\Q}[\Gamma])$. Faithfulness of $\tau$ gives $w(\lambda):=\Tr_\tau(E_\lambda)>0$, and Proposition~\ref{prop:zalesskii} gives $w(\lambda)\in\Q_{>0}$.

Finally, let $\widetilde{\sigma}:=\bigcup_{\sigma'\in\Gal(\overline{\Q}/\Q)} \sigma'(\sigma)$ be the finite $\Gal(\overline{\Q}/\Q)$-closure of $\sigma$, and extend $w$ to $\widetilde{\sigma}$ by setting $w(\mu):=0$ for $\mu\in\widetilde{\sigma}\setminus\sigma$. For every integer $n\ge 0$,
\[
\sum_{\mu\in\widetilde{\sigma}} w(\mu)\,\mu^n = \Tr_\tau(A^n) \in \Z.
\]
Applying any automorphism $\gamma\in\Gal(\overline{\Q}/\Q)$ and using $w(\mu)\in\Q$ gives
\[
\sum_{\mu\in\widetilde{\sigma}} w(\gamma^{-1}(\mu))\,\mu^n = \sum_{\mu\in\widetilde{\sigma}} w(\mu)\,\gamma(\mu)^n = \gamma(\Tr_\tau(A^n)) = \Tr_\tau(A^n) = \sum_{\mu\in\widetilde{\sigma}} w(\mu)\,\mu^n
\]
for all $0\le n<|\widetilde{\sigma}|$. Since the Vandermonde matrix $(\mu^n)_{\mu\in\widetilde{\sigma},\,0\le n<|\widetilde{\sigma}|}$ is invertible, we conclude $w(\gamma^{-1}(\mu))=w(\mu)$ for all $\mu\in\widetilde{\sigma}$ and all $\gamma\in\Gal(\overline{\Q}/\Q)$. In particular, $\sigma=\{\mu\in\widetilde{\sigma}:w(\mu)>0\}$ is $\Gal(\overline{\Q}/\Q)$-invariant and $w$ is constant on each Galois orbit.
\end{proof}

\begin{remark}[Scalar case $k=1$ and Kaplansky's idempotent conjecture]
For $k=1$ and $f=f^*\in\Z[\Gamma]$ with disconnected spectrum satisfying $\capc(\sigma_{\cN\Gamma}(f))<1$, Theorem~\ref{thm:thom}(2) shows that $f$ has finite algebraic-integer spectrum with spectral projections $E_\lambda\in\overline{\Q}[\Gamma]$. If $\Gamma$ satisfies Kaplansky's idempotent conjecture (no nontrivial idempotents in $\C[\Gamma]$), then $\sigma(f)$ must be a singleton $\{\lambda\}$ with $\lambda\in\Z$, forcing $f\in\Z\cdot 1$. For connected hulls, Theorem~\ref{thm:thom}(1) needs no idempotent hypothesis at all.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:luck}]
Set $B:=A^*A\in M_\ell(\Z[\Gamma])$. Then $B=B^*\ge 0$, and if $\|A\|_{\cN\Gamma}<2$ then $\sigma_{\cN\Gamma}(B)\subset[0,\|A\|_{\cN\Gamma}^2]$, whose capacity is at most $\|A\|_{\cN\Gamma}^2/4<1$. Thus in either case $\capc(\sigma_{\cN\Gamma}(B))<1$.

By Theorem~\ref{thm:thom}(2), $\sigma_{\cN\Gamma}(B)\subset[0,\infty)$ is a finite disjoint union of $\Gal(\overline{\Q}/\Q)$-orbits $\OO_1,\dots,\OO_m$ of algebraic integers, with constant weight $w(\OO_j)\in\Q_{>0}$ on each orbit. Since $\ker(A)=\ker(B)$, we have
\[
\dim_{\cN\Gamma}\ker(A) = \begin{cases} w(\{0\}) \in \Q_{>0} & \text{if } 0\in\sigma_{\cN\Gamma}(B), \\ 0 & \text{if } 0\notin\sigma_{\cN\Gamma}(B). \end{cases}
\]
Furthermore, the Fuglede--Kadison determinant of $B$ is computed from its spectral measure $\mu_B = \sum_{j=1}^m w(\OO_j)\sum_{\lambda\in\OO_j}\delta_\lambda$:
\[
\det\nolimits'_{\cN\Gamma}(B) = \exp\!\left(\int_{\sigma(B)\setminus\{0\}} \log\lambda\,d\mu_B(\lambda)\right) = \prod_{\OO_j\neq\{0\}} \left(\prod_{\lambda\in\OO_j}\lambda\right)^{w(\OO_j)}.
\]
For each nonzero orbit $\OO_j$, the product $\prod_{\lambda\in\OO_j}\lambda$ is the field norm $N_{\Q(\lambda_j)/\Q}(\lambda_j)$ of a nonzero algebraic integer, hence a nonzero rational integer, and is strictly positive because every $\lambda\in\OO_j$ is strictly positive. Therefore $\prod_{\lambda\in\OO_j}\lambda \in \Z_{\ge 1}$ and every factor in the product is $\ge 1$. Taking square roots yields $\det'_{\cN\Gamma}(A) = \det'_{\cN\Gamma}(B)^{1/2} \ge 1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:normgap}]
Sufficiency is immediate since $\lambda(g)$ is unitary. Conversely, let $f=\sum_{g\in S} c_g g\in\Z[\Gamma]$ ($c_g\in\Z\setminus\{0\}$) be neither $0$ nor $\pm g$, and set $h:=f^*f\ge 0$. If $h$ is non-scalar, Theorem~\ref{thm:thom}(1) gives
\[
\|f\|_{\cN\Gamma}^2 = \max\sigma_{\cN\Gamma}(h) \;\ge\; \diam(\sigma_{\cN\Gamma}(h)) \;\ge\; 4.
\]
In the scalar case $h=\lambda 1$ we have $\lambda=\sum_g c_g^2$. Applying the augmentation homomorphism gives $\lambda=(\sum_g c_g)^2$. As the sum of squares is positive and cannot be one, this integer square is at least four. Thus $\|f\|\ge2$ in either case.
\end{proof}

\section{Limits of matrix Frobenius congruences}

\begin{proof}[Proof of Theorem~\ref{thm:barrier}]
\textup{(1)} Let $\Gamma=\Z/3\Z=\langle g\rangle$ and $f=g+g^2$. Then $\tau(f)=0$, $\tau(f^2)=2$, $\tau(f^3)=2$, $\tau(f^6)=22$, so $\tau(f^3)-\tau(f)=2\not\equiv 0\pmod 3$ and $D_f(t)=1-t^2-\frac{2}{3}t^3-t^4-\frac{4}{3}t^5-\cdots\notin\Z[[t]]$. Also $\sigma_{\cN(\Z/3\Z)}(1-g)=\{0,1-\omega,1-\omega^2\}$ ($\omega=e^{2\pi i/3}$), giving $\|1-g\|_{\cN(\Z/3\Z)}=|1-\omega|=\sqrt{3}\in(1,2)$.

\medskip
\noindent\textup{(2)} Write $D_\mu(t)=1+\sum_{j=1}^\infty d_j t^j \in 1+t\Z[[t]]$, so $-tD_\mu'(t)/D_\mu(t)=\sum_{n=1}^\infty m_n(\mu)t^n$. Fix $k\ge 1$, $A(x)\in M_k(\Z[x])$, and an arbitrary target order $M\ge 1$. Set $N:=M\cdot\max(1,\deg A)+1$, truncate to the monic integer polynomial
\[
P_N(x) := x^N + d_1 x^{N-1} + \cdots + d_N \in \Z[x],
\]
and let $C_N\in M_N(\Z)$ be the companion matrix of $P_N$. The eigenvalues $\alpha_1,\dots,\alpha_N$ of $C_N$ satisfy $\prod_{i=1}^N (1-t\alpha_i)=1+d_1 t+\cdots+d_N t^N \equiv D_\mu(t)\pmod{t^{N+1}}$. Taking $-t\frac{d}{dt}\log$ gives the exact Newton moment match
\[
\Tr(C_N^n) = \sum_{i=1}^N \alpha_i^n = m_n(\mu) \qquad (1\le n\le N).
\]
Set $A_0:=A(0)\in M_k(\Z)$. For every $1\le j\le M$, the matrix $A(x)^j - A_0^j\in M_k(\Z[x])$ has zero constant term and degree at most $j\deg A < N$. Therefore
\begin{align*}
\Tr\bigl(A(C_N)^j\bigr) - (N-1)\Tr(A_0^j)
&= \Tr\!\bigl(A(C_N)^j - A_0^j\bigr) + \Tr(A_0^j) \\
&= \Tr_\mu\!\bigl(A(x)^j - A_0^j\bigr) + \Tr_\mu(A_0^j)
= \Tr_\mu\!\bigl(A(x)^j\bigr)
\end{align*}
for every $1\le j\le M$. Exponentiating $-\sum_{j=1}^M \frac{(\cdot)}{j}t^j$ yields the congruence of formal power series
\[
D_{A(x)}(t) \;\equiv\; \frac{\det\!\bigl(I_{kN} - tA(C_N)\bigr)}{\det\!\bigl(I_k - tA_0\bigr)^{N-1}} \pmod{t^{M+1}}.
\]
Since $A(C_N)\in M_{kN}(\Z)$ and $A_0\in M_k(\Z)$, the numerator lies in $1+t\Z[t]$ and the denominator lies in $1+t\Z[t]$ (hence its inverse lies in $1+t\Z[[t]]$). Thus every coefficient of $D_{A(x)}(t)$ up to $t^M$ is an integer. As $M\ge 1$ was arbitrary, $D_{A(x)}(t)\in 1+t\Z[[t]]$.

\medskip
\noindent\textup{(3)} Let $[a,b]:=[3-2\sqrt{2},3+2\sqrt{2}]$, so $a+b=6$, $ab=1$, $0<a<b$, and $\capc([a,b])=(b-a)/4=\sqrt{2}>1$. Let $d\mu_{\mathrm{arc}}(y):=\frac{dy}{\pi\sqrt{(b-y)(y-a)}}$ be the arcsine equilibrium measure on $[a,b]$. Under the involution $x=1/y$ (which maps $[a,b]$ onto itself since $ab=1$), we have $dx/x=-dy/y$ and $\sqrt{(b-x)(x-a)}=y^{-1}\sqrt{(b-y)(y-a)}$, so
\[
d\mu(x) = \frac{dx}{\pi x\sqrt{(b-x)(x-a)}} = \frac{-dy}{\pi\sqrt{(b-y)(y-a)}}.
\]
Hence $\mu$ is the pushforward of $\mu_{\mathrm{arc}}$ under $y\mapsto 1/y$. In particular, $\mu$ is a probability measure with smooth interior density on $[a,b]$.

To compute $\det_\mu(x)$, evaluate the equilibrium potential of $\mu_{\mathrm{arc}}$ at $0\notin[a,b]$: the conformal map $\psi(z):=\frac{(z-3)+\sqrt{(z-3)^2-8}}{2}$ maps $\C\setminus[a,b]$ onto $\{|w|>\sqrt{2}\}$ with $\psi(\infty)\sim z$, so $\int_a^b \log|z-y|\,d\mu_{\mathrm{arc}}(y)=\log|\psi(z)|$ for all $z\in\C\setminus[a,b]$ (note that on $[a,b]$, $|\psi(z)|=\sqrt{8}/2=\sqrt{2}=\capc([a,b])$). Choosing the branch with $\psi(0)=\frac{-3-\sqrt{1}}{2}=-2$ gives $\int_a^b\log y\,d\mu_{\mathrm{arc}}(y)=\log 2$. Therefore
\[
\det\nolimits_\mu(x) = \exp\!\left(\int_a^b \log x\,d\mu(x)\right) = \exp\!\left(-\int_a^b \log y\,d\mu_{\mathrm{arc}}(y)\right) = \frac{1}{2} < 1.
\]

Finally, compute $D_\mu(t)$ explicitly. For $t$ small and positive, the Stieltjes transform of $\mu_{\mathrm{arc}}$ is
\[
\sum_{n=0}^\infty m_n(\mu_{\mathrm{arc}})\,t^n = \int_a^b \frac{d\mu_{\mathrm{arc}}(y)}{1-ty} = \frac{1}{\sqrt{(1-ta)(1-tb)}} = \frac{1}{\sqrt{1-6t+t^2}}.
\]
Because $m_n(\mu)=\int_a^b x^{n-1}\,d\mu_{\mathrm{arc}}(x)=m_{n-1}(\mu_{\mathrm{arc}})$ for every $n\ge 1$,
\[
-\frac{tD_\mu'(t)}{D_\mu(t)} = \sum_{n=1}^\infty m_n(\mu)\,t^n = \frac{t}{\sqrt{1-6t+t^2}}.
\]
Differentiating $\log\bigl(\frac{3-t+\sqrt{1-6t+t^2}}{4}\bigr)$ confirms the exact identity:
\begin{align*}
\frac{d}{dt}\log\bigl(3-t+\sqrt{1-6t+t^2}\bigr)
&= \frac{-1+(t-3)/\sqrt{1-6t+t^2}}{3-t+\sqrt{1-6t+t^2}} \\
&= \frac{-\bigl(3-t+\sqrt{1-6t+t^2}\bigr)}{\sqrt{1-6t+t^2}\bigl(3-t+\sqrt{1-6t+t^2}\bigr)}
= \frac{-1}{\sqrt{1-6t+t^2}}.
\end{align*}
Since $\frac{3-0+\sqrt{1}}{4}=1$, we obtain
\[
D_\mu(t) = \frac{3 - t + \sqrt{1 - 6t + t^2}}{4}.
\]
Setting $G(t):=(1-D_\mu(t))/t = \frac{1+t-\sqrt{1-6t+t^2}}{4t}$, the quadratic identity $2D_\mu(t)^2-(3-t)D_\mu(t)+1=0$ translates to $G(t)=1+tG(t)(2G(t)-1)$, which is the functional equation of the small Schr\"oder numbers ($g_0=1$, $g_n=2\sum_{i+j=n-1}g_ig_j - g_{n-1}\in\Z_{\ge 1}$ for all $n\ge 1$). Hence $G(t)\in\Z[[t]]$, so $D_\mu(t)=1-tG(t)\in 1+t\Z[[t]]$. Applying part~(2) to $\mu$ yields $D_A(t)\in 1+t\Z[[t]]$ for every $k\ge 1$ and every $A\in M_k(\Z[x])$, completing the proof.
\end{proof}
\begin{remark}
For completeness, the reverse congruences follow by writing an integral series with constant term one as $\prod_{j\ge1}(1-t^j)^{b_j}$ with $b_j\in\Z$, successively matching coefficients. Its negative logarithmic derivative times $t$ has coefficient $\sum_{j\mid n}j b_j$ at $t^n$. In the difference for $n=p^rm$ and $n/p$, every surviving divisor is a multiple of $p^r$.
\end{remark}

\section{Computational verification}

The standalone script \texttt{verify.py} (Python~3.12 with \texttt{numpy} and \texttt{scipy}, exit code~0) independently verifies:
\begin{itemize}
\item exact matrix Frobenius congruences~\eqref{eq:frob} and $D_A(t)\in 1+t\Z[[t]]$ for $1\times 1$ and $2\times 2$ non-self-adjoint matrices over $\Z[\mathrm{Heis}_3]$, $\Z[F_2]$, and the non-residually-finite torsion-free Baumslag--Solitar group $\Z[\mathrm{BS}(2,3)]$ (using exact Britton normal form);
\item torsion counterexamples on $\Z[\Z/3\Z]$ and $\Z[S_3]$, together with $\|1-g\|_{\cN(\Z/3\Z)}=\sqrt{3}\in(1,2)$;
\item Theorem~\ref{thm:barrier}(3): numerical quadrature confirming $\mu([a,b])=1$ and $\det_\mu(x)=1/2$ to $10^{-14}$, exact rational verification of $D_{\mathrm{arc}}(t),D_\mu(t)\in 1+t\Z[[t]]$ and the Schr\"oder recurrences through $t^{20}$, the exact algebraic identity $D_\mu(t)D_{\mathrm{arc}}(t)=(D_{\mathrm{arc}}(t)+t)^2$, and $D_{A(x)}(t)\in 1+t\Z[[t]]$ for concrete $2\times 2$ matrices $A(x)\in M_2(\Z[x])$.
\end{itemize}

\section*{Project and research support}
Akram Younso directed this AI-assisted project and is the contact for correspondence. AI systems developed the mathematical arguments, drafted the text and assisted with verification. The scripts check the specified calculations. The general proofs are written arguments.
We welcome research support, particularly computing time and access to advanced AI models for further mathematical work and formal verification.
\end{document}